\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in,headheight=14pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{enumitem,fancyhdr,needspace,booktabs,tikz}
\usepackage[hidelinks,pdfcreator={},pdfproducer={}]{hyperref}
\hypersetup{pdftitle={Circular Flows and Modular Orientations of Signed Graphs},
 pdfauthor={Amir Jafari},pdfsubject={Circular flows, frame bases and prescribed boundaries},
 bookmarksnumbered=true}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2em}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[thm]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\mathsf T}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\phi_c(G)}
\newcommand{\la}{\lambda(G)}

\newcommand{\Top}{\operatorname{Top}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\sub}[1]{\par\Needspace{3.7\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title{\vspace{-1.2cm}\bfseries Circular Flows and Modular Orientations\\of Signed Graphs}
\author{Amir Jafari\\[3pt]\normalsize New Uzbekistan University}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
Let $t\ge2$ be real. A signed graph of edge-connectivity at least $2t$ has circular flow
number at most $2t/(t-1)$ if and only if its frustration index is even or at least $t$.
For integral $t$ we characterize equality by the parity of the number of negative edges
after certain contractions. When $t=2p+1$, equality implies the existence of an integer
flow with magnitudes in $\{p,p+1\}$. In particular, a $10$-edge-connected signed graph
admits a real circular $5/2$-flow exactly when its frustration index is neither one nor
three. If its circular flow number is $5/2$, it admits an integer flow with magnitudes
in $\{2,3\}$.

For every odd $q\ge3$, a signed graph with $q+2$ disjoint frame bases admits a bidirection
realizing any compatible boundary modulo $q$. With $q$ bases, failure forces three disjoint,
pairwise nonadjacent negative cycles and a connected set outside them adjacent to all three.
At modulus five and with seven disjoint frame bases, edge-connectivity six suffices to
prescribe any three signed values from $\{\pm2,\pm3\}$ in an integer flow with these
allowed values. This threshold is sharp. We also prove a two-element list theorem over
prime fields for signed graphs whose underlying simple graph is a forest.
\end{abstract}

\section{Introduction}

Suppose a signed graph has exactly three negative edges. Direct both ends of each negative
edge outwards and sum the flow equations over all vertices. The positive edges cancel, so
the three negative-edge values sum to zero. In a nowhere-zero flow the largest of their
magnitudes is the sum of the other two. No amount of edge-connectivity can bring the ratio
of the largest to the smallest magnitude below two.

A signature with any odd number of negative edges gives a similar obstruction. Our first theorem
shows that at the appropriate edge-connectivity this is the only obstruction to the
corresponding circular bound. Equality has a second source. Contracting balanced parts
can leave a regular signed graph with an odd number of negative edges. For odd integral $t$ the same contraction that prevents strict inequality
will let us construct an integer flow.

\sub{Signed graphs and flows}
All graphs are finite and may have parallel edges and loops. A link has distinct ends. A
bidirection assigns a direction to each end of an edge. The two ends of a positive edge point
in opposite senses, one in and one out. The ends of a negative edge both point in or both
point out. Fix a reference bidirection. In its incidence matrix $B$ an outgoing end
contributes $1$ and an incoming end contributes $-1$. Thus, up to column signs, the columns
$b_e$ are
\[
 e_u-e_v,\qquad e_u+e_v,\qquad 2e_u,\qquad 0
\]
for a positive link, a negative link, a negative loop and a positive loop, respectively. Here
$e_u$ is the unit vector at $u$. Reversing an edge negates its column. Switching at a vertex
negates its row and changes the signs of the incident links. A cycle, possibly a loop or a
pair of parallel links, is negative if it has an odd number of negative edges. A graph is
balanced if it has no negative cycle, equivalently if switching can make every edge positive.

Write $\eps(G)$ for the \emph{frustration index}, the minimum number of negative edges over
all switchings. For a vertex set $S$ let $\delta(S)$ be the set of links with just one end in
$S$. We write $\la$ for the minimum size of such a cut over nonempty proper $S$. Our
edge-connectivity statements concern graphs on at least two vertices, unless specified
otherwise.

A \emph{real circular $r$-flow} is a vector $f\in\R^E$ with $Bf=0$ and $1\le |f_e|\le r-1$ for
every $e$. We use the bidirected convention of Raspaud and Zhu~\cite{RZ}. The circular flow
number $\ph$ is the least such $r\ge2$, or infinity if there is no such flow. A finite infimum
is attained by compactness. Positive loops can be assigned any allowed values independently.

\begin{thm}[Circular flows]\label{main}
Let $t\ge2$ be real and $\la\ge2t$. Then
\[
     \ph\le \frac{2t}{t-1}
     \quad\Longleftrightarrow\quad
     \eps(G)\text{ is even or }\eps(G)\ge t .
\]
\end{thm}

For $t=5$ the bound is $5/2$. Thus at edge-connectivity ten, frustration index one
rules out a nowhere-zero flow, index three forces $\ph=3$ (apply the theorem at $t=3$
and use the opening example), and all other indices give $\ph\le5/2$.

For an integer $t\ge2$, consider partitions of $V(G)$ into at least two nonempty sets $S$ such
that $G[S]$ is connected and balanced and $|\delta(S)|=2t$ for every part. Switch the internal
edges of each part positive, contract the parts and discard their internal edges. The
resulting signed graph is $2t$-regular. The parity of its number of negative edges is well
defined. Two choices differ by switching whole parts, each of even degree in the quotient.

\begin{thm}[Equality]\label{eq}
Suppose $t\ge2$ is an integer, $\la\ge2t$, and $\eps(G)$ is even or at least $t$. Then
$\ph=2t/(t-1)$ if and only if at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\eps(G)=t$ and $t$ is odd.
\item Some partition as above gives a quotient with an odd number of negative edges.
\end{enumerate}
If neither holds, then, writing $n=|V(G)|$,
\[
                       \ph\le 2+\frac{2}{t-1+1/n}.
\]
\end{thm}

\sub{The integer question}
When $q=2p+1$, an integer flow with magnitudes in $\{p,p+1\}$ gives a real circular $q/p$-flow
on division by $p$. The converse fails even on bridgeless signed graphs~\cite[Proposition~5.3]{H}.
At the extremal value in Theorem~\ref{eq} it holds.

\begin{thm}[Integer flows at equality]\label{endpoints}
Let $q=2p+1\ge3$ and $\la\ge2q$. If $\ph=q/p$, then $G$ has an integer flow with magnitudes in $\{p,p+1\}$.
\end{thm}

\noindent
For instance, the all-negative $K_{11}$ has circular flow number exactly $5/2$
(Example~\ref{sharp}). Thus it has an integer flow of magnitudes two and three.
The general integer question at connectivity ten remains open here when $\ph<5/2$.

\sub{Orientations and bases}
Write $\Z_q=\Z/q\Z$. A boundary $\beta\in\Z_q^V$ is compatible if it belongs to the image of
$B$ over $\Z_q$. The graph is \emph{strongly $\Z_q$-connected} if every compatible $\beta$ is
$Bs$ modulo $q$ for some $s\in\{1,-1\}^E$. A bidirection realizing zero is a \emph{modulo
$q$-orientation}. For bridgeless signed graphs and $q=2p+1$, the latter is equivalent to the
integer conclusion of Theorem~\ref{endpoints} by Han, Li, Luo, Shi and
Zhang~\cite[Theorem~A]{H}.

Let $r(A)=\rank_{\R} B_A$, where $B_A$ consists of the columns indexed by $A$.
Write $r=r(E)$ and denote the rank lost by deleting $F$ from $H$ by
\[
                  d_H(F)=r(H)-r(H\setminus F)\qquad(F\subseteq H\subseteq E).
\]
A basis of the column matroid of $B$ is a \emph{frame basis}~\cite{Za}. Matroid
union~\cite{E} gives $q$ disjoint frame bases exactly when
\begin{equation}\label{base}
                       |F|\ge q\,d_E(F)\qquad(F\subseteq E).
\end{equation}
The signed modular Nash--Williams conjecture~\cite[Conjecture~1.1]{J} asserts that
\eqref{base} suffices for strong $\Z_q$-connectivity for odd $q$. For ordinary graphs this is
the spanning-tree theorem of~\cite[Theorem~8]{M}. The ternary case was proved
in~\cite[Theorem~1.2]{J}, even with an allowance of one edge in~\eqref{base}.

Two cycles are \emph{anticomplete} if they are vertex-disjoint and no link joins them.
Our first packing theorem allows two extra bases. The second describes a configuration
that any counterexample at the conjectured number of bases must contain.

\begin{thm}[Packing bound]\label{pack}
Let $q\ge3$ be odd. A signed graph is strongly $\Z_q$-connected if for every
$F\subseteq E$ with $d=d_E(F)>0$ we have
\[
       |F|\ge
       \begin{cases}
       q-1 & d=1,\\
       (q+2)d-4 & d\ge2 .
       \end{cases}
\]
In particular $q+2$ disjoint frame bases suffice. If no four negative cycles are
pairwise anticomplete, $q+1$ suffice.
\end{thm}

The rank-one bound is best possible, since $q-2$ parallel positive links give at most $q-1$
distinct signed sums. Unlike an edge-connectivity condition, the packing condition admits
bridges between unbalanced subgraphs.

\begin{thm}[The obstruction with $q$ bases]\label{hub}
Let $q\ge3$ be odd. For all $F\subseteq E$ assume $|F|\ge q-1$ when $d_E(F)=1$ and
$|F|\ge q\,d_E(F)$ when $d_E(F)\ge2$. If $G$ fails to be strongly $\Z_q$-connected, there are three pairwise
anticomplete negative cycles and a connected vertex set disjoint from the cycles with a
neighbour on each.
\end{thm}

\noindent
For example, put negative loops at alternate vertices of a path and replace each link by a
bundle of parallel positive links. There can be arbitrarily many pairwise anticomplete
negative cycles. No connected set outside three of them can be adjacent to all three. Taking
$q$ copies of every link and every loop suffices. Each basis may use one copy of
every path link together with one loop at a fixed vertex.

\sub{Previous results and the scope of this paper}
Raspaud and Zhu~\cite{RZ} gave the bound four at edge-connectivity four for signed
graphs admitting a nowhere-zero integer flow. For odd $q=2p+1$, Zhu~\cite{Zhu} calls a graph
\emph{essentially $q$-unbalanced} if every switching has either an even number or at least $q$
negative edges. Under $\la\ge2q$ this is precisely the condition in Theorem~\ref{main}.
Indeed, if a minimum signature has fewer than $q$ negative edges, any different switching of
the edge signs changes at least $2q$ links and leaves more than $q$ negative edges.

Under essential $q$-unbalance, the general connectivity bounds for a modulo $q$-orientation in
Zhu~\cite{Zhu}, Lu, Miao, Tian and Zhang~\cite{LMTZ}, and~\cite[Theorem~24]{M} are $6q-7$,
$6q-10$ and $2q+2$, respectively. Theorem~\ref{main} reaches $2q$ for the real flow, as
proposed for $q=5$ in~\cite[Section~8.1]{J}. Theorem~\ref{endpoints} reaches $2q$ for the
integer flow in the equality case. For $q=3$ the integer conclusion at connectivity six was
already proved in~\cite[Theorem~1.3]{J}. For $p\ge5$ the real threshold $2q$ cannot be lowered
even for ordinary graphs, by Han, Li, Wu and Zhang~\cite{HLWZ} and the ordinary
equivalence between circular flows and modulo orientations.

Theorem~\ref{pack} addresses the packing question for all odd moduli and arbitrary compatible
boundaries. Theorem~\ref{hub} strengthens the full-packing case of~\cite[Theorem~8.1]{J},
which assumed at most two pairwise anticomplete negative cycles. Neither theorem settles the
unrestricted conjecture. Section~\ref{sec:pin} distinguishes choosing residues from lifting a given
residue vector. At five, with seven disjoint frame bases, we can prescribe any three exact values at
edge-connectivity six. Lifting every compatible full residue vector with the same
three prescriptions requires edge-connectivity seven. Both bounds are sharp.
Section~\ref{sec:forest} proves a two-element list theorem for forests of parallel links
and asks whether the same conclusion holds for all signed graphs.

\section{Approximation and signed rounding}\label{sec:tools}

We choose a real vector near the centre of a box and then find a binary vector with
exactly the same boundary. For a circular flow we take the difference of the two vectors. For
a modular orientation we keep the binary vector. The two arguments therefore use
different lattice spacings. For a real flow, the boundary may be any point of
$B\Z^E$. For a prescribed modular boundary we need a specified coset of $qB\Z^E$.
At the larger spacing some coordinates may reach the faces of the box. Sections~\ref{sec:lift}
and~\ref{sec:pack} use a choice among tied lattice points to control these coordinates.

\sub{Rank and image}
In auxiliary graphs we allow half-edges with column $\pm e_v$ and call a vertex incident with
one a \emph{site}. Half-edges belong to no cycle. A connected component on $m$ vertices has
rank $m-1$ when it is balanced and has no site, and rank $m$ otherwise. Indeed, switch a
spanning tree positive. Its columns generate the integral vectors of total zero. A negative
edge adds a column of total $\pm2$ and a half-edge one of total $\pm1$. Thus a full-rank component gives the even-total lattice without sites
and the entire lattice with a site. Modulo an
odd integer both give the entire module. These observations apply to every subgraph, including
isolated vertices. In particular the ranks over any odd prime field are the real ranks.

\sub{The parity obstruction}
For $h\in B\Z^E$ and $\eta\in\{0,1,-1\}^V$ put $d_e=b_e^\tr\eta$ and
\begin{equation}\label{slack}
 D_h(\eta)=\sum_e(d_e)_+-\eta^\tr h
 =\sum_{d_e>0}d_e(1-X_e)+\sum_{d_e<0}|d_e|X_e
 \qquad (BX=h),
\end{equation}
where $x_+=\max(x,0)$. This is an integer. The \emph{zero components} are the components
induced by the vertices where $\eta$ vanishes. A zero component $R$ containing no site is
\emph{odd} if
\begin{equation}\label{odd}
            h(R)-\sum_{e\in\delta(R),\,d_e>0}\one_R^\tr b_e
            \quad\text{is odd}.
\end{equation}
Here $h(R)=\sum_{v\in R}h_v$ and $\one_R$ is the indicator of $R$. Maximizing $\eta^\tr By$ on
the binary cube fixes every edge of $\delta(R)$. Formula~\eqref{odd} says that the remaining
total demand on $R$ has the wrong parity for internal edges alone.

\begin{lem}[{\cite[Lemma~4.1]{J}}, binary case]\label{round}
If $h\in B\Z^E$ and $By=h$ has no binary solution, there is an $\eta$ whose $\ell$ odd zero
components are all unbalanced and for which
\[
                 D_h(\eta)\le
                 \begin{cases}
                 \ell-2 &\text{without half-edges},\\
                 \ell-1 &\text{with half-edges}.
                 \end{cases}
\]
\end{lem}

\noindent
Distinct zero components have no link between them, so their cuts are disjoint. If $0\le a\le
X_e\le1-a$ for every $e$, each of the cut edges contributes at least $a$ in~\eqref{slack}. We
record the consequence for circular flows.

\begin{lem}\label{realround}
Suppose $G$ has no half-edges, $0<a\le1/2$, $a\la\ge1$, $X\in[a,1-a]^E$ and $BX\in B\Z^E$.
There is a real flow $f$ with $a\le |f_e|\le1-a$ for every edge. Open bounds on $X$ give open
bounds on $|f|$.
\end{lem}
\begin{proof}
An obstruction for $h=BX$ would require $\ell\ge2$, so all the odd zero components would be
proper. It would give $\ell-2\ge D_h(\eta)\ge a\la\ell\ge\ell$, a contradiction. Take
a binary solution $y$ and put $f=X-y$. Then $Bf=0$ and $|f_e|$ is either $X_e$ or $1-X_e$.
\end{proof}

\sub{Choosing a nearest lattice point}
We give a common proof of the approximation steps used here and in Section~\ref{sec:lift}. In
real matrix calculations on a list $H$, retain independent rows of $B_H$ and denote the
resulting matrix by $A$, with columns $a_e$. The projection to these rows is injective on the
column space. For $c_e>0$ let
\[
             W=\operatorname{diag}(c_e),\qquad M=AWA^\tr,\qquad
             \theta_e=c_e a_e^\tr M^{-1}a_e .
\]
Assume positive rank. For $c_e=\exp(v_e)$, the numbers $\theta_e$ are the partial derivatives
of $\log\det M$ with respect to $v_e$. These are the leverage scores of the weighted columns.
We use the log-determinant method of Barthe~\cite{Ba}, as in~\cite{ABD,M}, with the choice
among ties from~\cite[Lemma~4.6]{J}.

\begin{lem}\label{nearest}
Fix positive weights $c_e$. For every $b$ in the real column space of $B_H$
and $L>0$ there is a vector $X$ such that
\[
                B_HX\in b+L B_H\Z^H,\qquad
                |X_e-1/2|\le L\theta_e/2.
\]
If $w$ is nonorthogonal to every column of $B_H$, the choice can be made so that at equality $X_e-1/2$ has the sign of $w^\tr b_e$.
\end{lem}
\begin{proof}
For $h\in b+L B_H\Z^H$ let $\bar h$ be its projection onto the retained rows. Minimize $u^\tr
M^{-1}u$ for $u=\bar h-A\one/2$, breaking ties by maximizing $w^\tr h$ if $w$ is given. The projected coset lies in a translate of $L\Z^{r(H)}$, so the minimum and the tie
choice exist. Put $X=\one/2+WA^\tr
M^{-1}u$. Then $AX=\bar h$, so $B_HX=h$. Comparison with $h\pm Lb_e$ gives
\[
                    |a_e^\tr M^{-1}u|\le L a_e^\tr M^{-1}a_e/2.
\]
Multiply by $c_e$. At the upper endpoint $h-Lb_e$ ties, so $w^\tr b_e>0$. The lower endpoint is symmetric.
\end{proof}

\sub{Shifting the interval}
For $t>1$ set
\[
 a_t=\frac{t-1}{2t},\qquad I_t=[a_t,1-a_t].
\]
The next form of shifted approximation allows us to fix edges before applying Lemma~\ref{realround}.

\begin{lem}\label{shift}
Let $t>1$ and suppose $|F|\ge t\,d_H(F)$ for every $F\subseteq H$. For every $b$ in the real
column space of $B_H$ there is an $X\in I_t^H$ with $B_HX\in b+B_H\Z^H$. If all inequalities
for nonempty $F$ are strict, all coordinates may be taken in the open interval.
\end{lem}
\begin{proof}
This is the column form of~\cite[Lemma~3]{M}. By Lemma~\ref{nearest} it is enough
to make all the leverage scores at most $1/t$, up to a limiting argument.
Rank zero is immediate. For $\alpha>1/t$, minimize
\[
            \log\det\big(A\operatorname{diag}(\exp v_e)A^\tr\big)
                         -\alpha\sum_{e\in H}v_e
                    \qquad\text{over }v_e\le0.
\]
To see that a minimum exists, put $u_e=-v_e$ and take a greedy basis $T$ in increasing order
of $u_e$. For $F_x=\{e:u_e\ge x\}$, the basis contains $d_H(F_x)$ edges of $F_x$ since its
complement in $T$ spans $H\setminus F_x$. Hence
\[
             \sum_{e\in T}u_e=\int_0^\infty d_H(F_x)\,dx
                    \le\frac1t\sum_{e\in H}u_e .
\]
The term of the Cauchy--Binet expansion indexed by $T$ bounds the objective below by
$(\alpha-1/t)\sum_e u_e$, since a nonzero integral minor has magnitude at least one. At a
minimizer each partial derivative is nonpositive, as decreasing any coordinate is feasible.
Thus $\theta_e\le\alpha$.

Use Lemma~\ref{nearest} with $L=1$ and let $\alpha$ decrease to $1/t$. A convergent
subsequence of the bounded vectors $X$ has the required limit, since $b+B_H\Z^H$ is closed. If
all the inequalities are strict, increase $t$ slightly before applying the result.
\end{proof}

A fractional packing of frame bases assigns nonnegative weights to bases with total weight at
most one on each edge. If its value is at least $t$, summing the inequality $|F\cap T|\ge
d_E(F)$ over weighted bases $T$ gives the hypothesis of Lemma~\ref{shift}. Taking $b=0$, using
Lemma~\ref{realround} and dividing by $a_t$ proves the following signed counterpart
of~\cite[Theorem~20]{M}.

\begin{cor}\label{fractional}
If $G$ has a fractional packing of frame bases of value $t>1$ and $\la\ge2t/(t-1)$, then
$\ph\le2t/(t-1)$. In particular, for $t\ge3$ edge-connectivity three suffices under the
packing hypothesis.
\end{cor}

\Needspace{7\baselineskip}
\section{The circular bound and the equality cases}\label{sec:real}

Write $s=\eps(G)$ and $n=|V(G)|$ throughout this section. If a flow has all
magnitudes in $I_u$, division by $a_u$ gives a circular $2u/(u-1)$-flow. We will
first use $u=t$. For the quantitative gap in Theorem~\ref{eq} we use $u=t+1/n$.

\sub{Necessity in Theorem~\ref{main}}
In a minimum signature let $N$ denote the $s$ negative edges, with both ends directed
out. Summing all equations gives $\sum_{e\in N} f_e=0$. If $s$ is odd, one sign occurs at
least $(s+1)/2$ times. Magnitudes in $[1,(t+1)/(t-1)]$ therefore require
\begin{equation}\label{necessary}
                 s+1\le(s-1)\frac{t+1}{t-1},
\end{equation}
which says $s\ge t$. More generally, an odd signature of size $s>1$ forces $\ph\ge 2s/(s-1)$,
and $s=1$ precludes a nowhere-zero flow.

\sub{Fixing some edges at the midpoint}
Suppose $E=H\mathbin{\dot\cup}F$, the edges of $H$ have been switched positive and there is a
vector $w\in\{\pm1/2\}^F$ with $B_Fw$ of total zero on each component of $(V,H)$. Then $-B_Fw$
is in the real column space of $B_H$. If the deletion inequalities of Lemma~\ref{shift} hold
on $H$ at a parameter $u\ge t$, use the lemma with $b=-B_Fw$ and take $X_F=\one/2$. Since
$X_F-w$ is integral,
\[
                  BX=B_HX_H+B_FX_F\in B\Z^E.
\]
Now $a_u\la\ge a_t\la\ge t-1\ge1$. Lemma~\ref{realround} gives $\ph\le2u/(u-1)$. In particular
the rounding is on the original graph, even when $(V,H)$ is disconnected.

\begin{proof}[Proof of sufficiency in Theorem~\ref{main}]
First suppose $s<t$ is even. Take $F=N$ and let $H$ be the positive edges. The graph $(V,H)$
is connected since $s<\la$. For $D\subseteq H$ such that $H\setminus D$ has $k\ge2$
components, summing the cuts of the components in $G$ gives
\[
                    |D|\ge tk-s>t(k-1)=t\,d_H(D).
\]
For nonempty $D$ with $k=1$ the inequality is also strict. Give the edges of $N$ equally many
values $1/2$ and $-1/2$. The preceding argument applies with some $u>t$, by finiteness.

Now suppose $s\ge t$. Since $G$ is unbalanced, $d_E(F)$ counts the balanced components of
$G-F$, including isolated vertices. If one spans $V$, making it positive shows that $|F|\ge
s\ge t$ and $d_E(F)=1$. Otherwise the balanced components have proper vertex sets $S_i$,
whence
\begin{equation}\label{cutcount}
                  2|F|\ge\sum_i|\delta(S_i)|\ge 2t\,d_E(F).
\end{equation}
Use Lemmas~\ref{shift} and~\ref{realround} on the entire graph with $b=0$.
\end{proof}

\sub{Tight deletions}
Call $F$ tight at $t$ when $|F|=t\,d_E(F)$. Suppose $s\ge t$ and $F$ is nonempty and tight. If
$G-F$ is connected and balanced, switching it positive leaves precisely the $t=s$ edges of $F$
negative. In every other case equality holds throughout~\eqref{cutcount}. Each edge of $F$ must be counted twice, so it joins two different balanced components. No unbalanced component
can remain, by connectivity. Thus the components induce exactly the parts described before
Theorem~\ref{eq} when $t$ is integral.

For an inclusion-maximal tight $F$, possibly empty, put $H=E\setminus F$. Every nonempty
$D\subseteq H$ satisfies
\begin{equation}\label{strictH}
       |D|>t\,d_H(D),
\end{equation}
by applying the deletion bound to $F\cup D$ and subtracting the equality for $F$. When $t$ is
integral, the slack in~\eqref{strictH} is at least one. Since $d_H(D)\le n$, the closed
deletion inequalities on $H$ hold at $u=t+1/n$.

\begin{proof}[Proof of Theorem~\ref{eq}]
Condition (i) gives equality by~\eqref{necessary}. In (ii) a flow descends to the quotient by
summing the equations within each part. A strictly better flow could be rescaled to have all
magnitudes strictly between $1-1/t$ and $1+1/t$. Reverse edges to make the rescaled values
positive. Replacing every value by one changes the boundary at each quotient vertex by less
than $2t/t=2$. The new boundary is even at each vertex, hence zero. Summing the unit equations
now forces an even number of negative edges, a contradiction.

Conversely suppose neither condition holds. Write $u=t+1/n$. When $s<t$ the strict deletion
bounds on the positive subgraph in the proof of Theorem~\ref{main} have integral slack, so the
same proof applies at $u$. For $s\ge t$ choose an inclusion-maximal tight $F$ as above. If $F$
is empty, apply Lemmas~\ref{shift} and~\ref{realround} directly at $u$.

Otherwise switch $H$ positive. In the connected case the $t$ negative edges of $F$ have even
cardinality by the absence of (i). In the disconnected case the quotient has an even number of
negative edges by the absence of (ii). In either case the quotient, retaining the edges of $F$
as loops in the one-vertex case, is connected with even degrees and an even number of negative
edges. It has a bidirection of zero boundary. Indeed, follow an Euler tour and give opposite
incidences to each arrival and the next departure. Each negative edge reverses the traversal
convention, so the assignment closes. Half the resulting sign vector gives the required $w$ on
$F$. Fix these edges at the midpoint as above and use~\eqref{strictH} at $u$. This gives the
claimed improvement.
\end{proof}

\begin{example}[Sharpness for every integral parameter]\label{sharp}
For odd $t$ the all-negative $K_{2t+1}$ has frustration index $t(2t+1)-t(t+1)=t^2$ by the
maximum cut formula. Its singleton partition witnesses (ii). For even $t$ change one edge to
positive. The frustration index decreases by at most one and the number of negative edges is
now odd. In both cases the bound is attained.

In fact the frustration index can be arbitrarily large for each fixed integer $t\ge2$. On
$\Z_m$ for a prime $m>2t$ take the links of differences $1,\ldots,t$, one undirected link
$\{i,i+j\}$ for each $i$ and $1\le j\le t$. These are $t$ edge-disjoint Hamilton cycles, so
the graph is $2t$-regular and $2t$-edge-connected. Make all edges negative, changing one if
needed for odd parity. Consecutive disjoint triples give at least $\lfloor m/3\rfloor-1$
disjoint negative triangles. For large $m$ the singleton partition again gives equality.
\end{example}

\section{Integer flows at equality}\label{sec:integer}

A tight deletion reduces the problem to a quotient of even degrees. We first give an
orientation lemma which also permits two vertices of odd degree. The Eulerian case also
follows from McCarty's min--max theorem for rooted circuits~\cite[Theorem~2.1]{Mc}. The direct
proof below uses only Lemma~\ref{round} and the two cut bounds.

\begin{lem}\label{tworoots}
Let $q\ge3$ be odd. Suppose a connected signed graph has at most two vertices of odd degree.
Assume every nontrivial even cut has size at least $2q$ and every odd cut has size at least
$q$. Then it has a modulo $q$-orientation if and only if it is essentially $q$-unbalanced. Moreover, if the graph is essentially $q$-unbalanced, all degrees are
even and the number of negative edges is odd, then for any vertex $v$ there is a
bidirection of integer boundary $2q e_v$.
\end{lem}
\begin{proof}
In any switching, the total boundary is twice a signed sum over the negative edges. If there
are fewer than $q$ negative edges and their number is odd, the signed sum has absolute value
strictly between zero and $q$. This proves necessity.

Assume henceforth that $G$ is essentially $q$-unbalanced. Let $m$ be the current number of negative edges. Define an integer vector $z$ as follows. With
all degrees even, take $z=0$ for even $m$ and $z=2e_v$ for odd $m$, where $v$ is the
prescribed vertex. With two odd vertices $u,v$, take $z=e_u-e_v$ for even $m$ and $z=e_u+e_v$
for odd $m$. We seek $Bs=qz$. Switch $z$ along with the rows of $B$. In every resulting signature
we have
\begin{equation}\label{parityz}
              \|z\|_1\le2,\qquad z(V)\equiv 2m\pmod4,
\end{equation}
where $m$ is updated after switching. Indeed, switching a vertex changes the parity of $m$
exactly at an odd-degree vertex, which is also exactly when $z(V)$ changes by
two modulo four.

The vector $h=(B\one+qz)/2$ is integral by degree parity. Its total is even
by~\eqref{parityz}, since $\one^\tr B\one\equiv 2m\pmod4$. In the balanced case switch all
edges positive. Now $z(V)=0$ by~\eqref{parityz}, so $h$ has total zero. Thus $h\in B\Z^E$ in
either case.

Suppose $By=h$ has no binary solution. For the potential in Lemma~\ref{round},
substitution of $h$ into~\eqref{slack} gives
\begin{equation}\label{smallz}
        2D_h(\eta)=\sum_e |b_e^\tr\eta|-q\eta^\tr z\le 2\ell-4 .
\end{equation}
The zero potential has $D_h=0$ and $\ell\le1$, so $\eta\ne0$. Write
$A=\{v:\eta_v\ne0\}$ and $j=|\eta^\tr z|\le2$.

Suppose first that $\ell\ge1$. Each odd zero component is proper and its cut
contributes at least $q$ to the sum in~\eqref{smallz}. If $j=2$, all odd-degree
vertices lie in $A$. Each zero component then has an even cut, of size at least
$2q$. The cuts are disjoint, whence
\[
  2D_h(\eta)\ \ge\
  \begin{cases}
      q\ell-q   & j\le1,\\
      2q\ell-2q & j=2.
  \end{cases}
\]
Both lower bounds exceed $2\ell-4$, even when $\ell=2$.

It remains to handle $\ell=0$. If $A\ne V$, then $|\delta(A)|\ge qj$ by the
same cut parity argument. If $A=V$, switch to make $\eta=\one$. Now the sum of
absolute values in~\eqref{smallz} is $2m$ in the new signature. By~\eqref{parityz},
either $z(V)\le0$ or $z(V)=2$ and $m$ is odd. In the latter case essential
$q$-unbalance gives $m\ge q$. In both cases $D_h(\eta)\ge0$, contradicting
\eqref{smallz}. Thus $By=h$ has a binary solution and $s=2y-\one$ works.
\end{proof}

\sub{Lifting from a quotient}
A tight deletion detected equality in the real problem. For the integer problem we can
allow one extra deleted edge. It can create at most two odd vertices in the quotient,
which is why we proved Lemma~\ref{tworoots} in that generality.

\begin{prop}\label{strongend}
Let $q=2p+1\ge3$, $\la\ge2q$ and $\eps(G)$ be even or at least $q$. Each of the following
conditions suffices for an integer flow with magnitudes in $\{p,p+1\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\eps(G)\le q+1$.
\item Some $F\subseteq E$ has $d_E(F)>0$ and $|F|\le q\,d_E(F)+1$.
\item $G$ has at most two odd-degree vertices.
\end{enumerate}
In particular, the conclusion holds if there is a partition as in Theorem~\ref{eq}(ii),
regardless of the parity of the negative edges in its quotient.
\end{prop}
\begin{proof}
It suffices to find a modulo $q$-orientation. In fact, we can keep every
residue after multiplying the signs by $p$. Given $Bs\equiv0\pmod q$, choose $\varphi_e\in\{p,p+1\}$ congruent to
$ps_e$. Then $B\varphi/q\in B\Z^E$ by the lattice description and oddness of $q$. The proof of
Lemma~\ref{realround} with $X=\varphi/q$ and $a=p/q$ gives binary $y$ with $By=BX$, so
$\varphi-qy$ works.

Condition (iii) follows from Lemma~\ref{tworoots}. For (i) and (ii), put $s=\eps(G)$.
If $s<q$, switch to a minimum signature. Orient half the negative edges outwards and
half inwards. Their boundary has total zero. The positive graph has at least
$qk-s\ge q(k-1)$ links across every partition into $k\ge2$ parts. Thus it has $q$
disjoint spanning trees~\cite{NW,T}. Its edges can cancel the boundary modulo $q$
by~\cite[Theorem~8]{M}, since two is invertible modulo $q$.

Suppose now $s\ge q$. If $s\le q+1$, deleting the negative edges of a minimum
signature leaves a connected balanced graph, so (ii) holds. It remains to prove (ii).
Minimize
\[
            \sigma(F)=|F|-q\,d_E(F)
                  \quad\text{over all }F\text{ with }d_E(F)>0 .
\]
For a minimizer $F$, write $d=d_E(F)$ and $H=E\setminus F$. Section~\ref{sec:real}
and (ii) give $0\le\sigma(F)\le1$. There are $d$ balanced components of $(V,H)$.
If there were also an unbalanced component, summing the cuts of all the components
would give $2|F|\ge2q(d+1)$, a contradiction.

Switch all edges of $H$ positive and contract its components, retaining every edge
of $F$, including those that become loops. Call the quotient $Q$. Every switching
of $Q$ lifts to a switching of $G$ with the same negative-edge count. Every nontrivial
cut of $Q$ lifts to a cut of $G$. For $d\ge2$, each vertex of $Q$ has degree at
least $2q$ and the total degree is at most $2qd+2$. Thus at most two vertices
have odd degree. This holds also for $d=1$. Apply Lemma~\ref{tworoots} to $Q$.

Finally, partition any one component of $(V,H)$ into $k\ge2$ parts and let $D$
be its set of crossing edges in $H$. We have $d_E(F\cup D)\ge d+k-1$.
Minimality of $\sigma(F)$ gives
\[
                |D|\ge q\big(d_E(F\cup D)-d\big)\ge q(k-1).
\]
Hence every nonsingleton component contains $q$ disjoint spanning trees.
The quotient equation says that the residual boundary has total zero modulo $q$
in each component. Apply~\cite[Theorem~8]{M} inside each one to finish the lift.

For the last assertion, if $G$ is balanced then (i) holds. Otherwise the crossing
set of the partition has $q$ times as many edges as there are parts, and deleting
it loses one rank per part. This gives (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{endpoints}]
Theorem~\ref{main} gives the frustration condition. The two cases of
Theorem~\ref{eq} are covered by (i) and the last assertion of
Proposition~\ref{strongend}, respectively.
\end{proof}

\begin{cor}\label{strictgap}
Suppose $\la\ge2q$ and $G$ is essentially $q$-unbalanced, where $q=2p+1\ge3$.
If $G$ has no modulo $q$-orientation, then $\eps(G)\ge q+2$, there are at least
four odd-degree vertices, and, writing $n=|V(G)|$,
\[
          |F|\ge q\,d_E(F)+2 \quad(d_E(F)>0),
          \qquad
          \ph\le 2+\frac{2}{q-1+2/n}.
\]
\end{cor}
\begin{proof}
An integer flow of the indicated magnitudes reduces modulo $q$ to $p$ times
a sign vector, and $p$ is a unit modulo $q$. Thus all three conditions in
Proposition~\ref{strongend} fail. Since $d_E(F)\le n$, the deletion inequalities
of Lemma~\ref{shift} hold at $t=q+2/n$, including for zero rank drops.
Apply that lemma with $b=0$ and then Lemma~\ref{realround}.
\end{proof}

\section{Choosing the lift for a prescribed boundary}\label{sec:lift}

For odd $q$, writing $s=2y-\one$ reduces $Bs=\beta$ modulo $q$ to realizing the compatible
target $(\beta+B\one)/2$ with binary entries. Choose $a\in\Z^E$ with $Ba\equiv(\beta+B\one)/2\pmod q$.
We seek a boundary $h\in Ba+qB\Z^E$ that can be realized exactly. What matters for Lemma~\ref{round} is the distance of each coordinate of a real
solution $BX=h$ from the ends of $[0,1]$.

The obstruction of Lemma~\ref{round} singles out disjoint cuts. A spanning
tree crosses each of them. This suggests assigning the available distance from
the faces of the box according to the edge probabilities of a random spanning tree.

Write $g(A)$ for the ordinary graphic rank of the links of $A$, ignoring signs, loops and
half-edges. Take a matrix $C$ with ordinary incidence columns for the links and zero columns
elsewhere. The next lemma fits the signed and ordinary incidence matrices into
one minimization.

\begin{lem}[Two ranks]\label{metric}
Let $D$ be a nonempty list of nonzero signed incidence columns and suppose $\tau\ge0$ satisfies
\[
 |D|=qr(D)+\tau g(D),\qquad
 |A|<qr(A)+\tau g(A)\quad(\varnothing\ne A\subsetneq D).
\]
Fix $w$ with $w^\tr b_e\ne0$ for all $e\in D$. There is a convex combination $\mu$ of
incidence vectors of graphic bases of $D$ such that for every integral $a$ there are $h\in
B_Da+qB_D\Z^D$ and $B_DX=h$ with
\begin{equation}\label{margin}
                   |X_e-1/2|\le (1-\tau\mu_e)/2.
\end{equation}
At equality $X_e-1/2$ has the sign of $w^\tr b_e$.
\end{lem}

\begin{proof}
Retain independent rows of $B_D$ and $C_D$ for real matrix calculations,
writing $A,C$ for the resulting matrices. Denote the columns of $A$ by $\widetilde b_e$. For $c_e=\exp(t_e)$ let $W=\operatorname{diag}(c_e)$ and
minimize
\[
 \mathcal L(t)= q\log\det(AWA^\tr)+\tau\log\det(CWC^\tr)-\sum_{e\in D}t_e
 \qquad\text{on }\sum_e t_e=0.
\]
The empty determinant is one. To see that a minimum exists, order $t_1\ge\cdots\ge t_m$,
$m=|D|$. In each matrix choose a greedy basis in this order. It meets each prefix $[i]$ in its
rank. Keeping just the two corresponding terms in the Cauchy--Binet expansions and summing by
parts bounds $\mathcal L$ below by a constant plus
\[
             \sum_{i<m}(t_i-t_{i+1})\big(qr([i])+\tau g([i])-i\big).
\]
There are finitely many possible prefixes, so for $m>1$ this grows at least as a positive
multiple of $t_1-t_m$, up to a constant. The case $m=1$ is immediate.

The objective is invariant under translation by a constant vector. At a minimum its gradient
is therefore zero. With $M=AWA^\tr$ we obtain
\begin{equation}\label{lev}
             q c_e \widetilde b_e^\tr M^{-1}\widetilde b_e+\tau\mu_e=1,
       \qquad
             \mu_e=\frac{\partial}{\partial t_e}\log\det(CWC^\tr).
\end{equation}
Expanding the second determinant shows that $\mu_e$ is the probability of inclusion of $e$ in
a graphic basis sampled with weights proportional to its squared minor times the product of
the $c_f$ on the basis.

Apply Lemma~\ref{nearest} to the original columns of $D$ with $b=B_Da$, lattice spacing $L=q$
and these weights. Equation~\eqref{lev} gives~\eqref{margin} including the tie rule.
\end{proof}

By~\eqref{slack}, the chosen boundary satisfies
\begin{equation}\label{pay}
               D_h(\eta)\ge\frac{\tau}{2}\sum_{e\in D}\mu_e|d_e|.
\end{equation}
Equality forces $d_e$ to have the sign of $w^\tr b_e$ whenever $d_e\ne0$. If $D$ spans a
larger list of nonzero columns with the same modular image, take $w$ nonorthogonal
to all of them. First set each extra coordinate to one for $w^\tr
b_e>0$ and zero otherwise. Subtract these contributions before using the lemma and restore
them afterwards. They contribute nonnegative slack, and equality still forces the sign rule on
the entire list.

\begin{lem}[Zero vertices, cf.~{\cite[proof of Theorem~8.1]{J}}]\label{tie}
In a connected graph without zero columns we can switch and choose $w$ so that every potential
satisfying the sign rule has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item With sites, every zero vertex has a path of zeros to a fixed site.
\item Without sites, if the zero vertices contain a negative cycle, they induce a connected graph.
\end{enumerate}
\end{lem}
\begin{proof}
Switch a rooted spanning tree positive and use distinct positive weights increasing away from
the root. The sign rule makes $\eta$ nondecreasing along paths from the root. With sites root
at a site, whose half-edge forces the root value to be nonnegative. This proves (i).

For (ii) the assertion is immediate if no negative cycle misses a vertex. Otherwise choose a
negative cycle $L$ and a component $K$ of $G-V(L)$ maximizing $|V(K)|$ over such choices. Let
$v\in V(L)$ have a neighbour in $K$. The subgraph outside $K\cup\{v\}$ is balanced, since a
negative cycle there would leave $K$ and $v$ in a larger component. Start the tree with the
path around $L$ from a root $u$ to $v$ omitting the closing edge $vu$, attach a spanning tree
of $K$ through $v$, and extend. For a loop take $u=v$. The closing edge is negative after
switching. If $\eta_u=-1$, it forces $\eta_v=1$ or gives a contradiction for a loop. All zeros
then lie in the balanced remainder. Otherwise all zero vertices have a zero path to the root.
\end{proof}

\section{From frame packings to modular orientations}\label{sec:pack}

\sub{Reduction to a flat}
We give the common induction for Theorems~\ref{pack} and~\ref{hub} first.
The induction chooses a minimal flat, solves on the contraction, then realizes the
residual boundary on that flat. In the last step we need only a single estimate
on the slack of a possible obstruction.

Let $f$ be a function on the positive integers with $f(1)=q-1$ and $f(i)/i$
nondecreasing. Assume
\begin{equation}\label{drop}
              |D|\ge f(d_E(D))\qquad(D\subseteq E,\ d_E(D)>0).
\end{equation}
We induct on rank, allowing half-edges. Discard zero columns and work componentwise. Deleting edges of a single
component gives the same rank drop in that component as in the whole graph. Rank zero is immediate. A flat contains
every column in its real span. Choose an inclusion-minimal nonempty flat $F$ with $|F|\ge
f(r(F))$. Take $D=E$ in~\eqref{drop} to see that the whole set qualifies. Put $s=r(F)$. Each sublist of rank $0<i<s$
in $F$ has size strictly less than $f(i)$ by taking its closure. Consequently $F$ has only one
component with edges. Otherwise, adding the strict bounds on these components and using
monotonicity gives $|F|<f(s)$.

To contract $F$, let $U$ be the vertices of this component. If it is balanced without sites,
switch it positive and identify $U$. Otherwise it has full row rank on $U$. Delete these
vertices, making links leaving $U$ into half-edges at their other ends. In this case flatness
includes all internal edges and sites on $U$. These operations give the quotient by the span
of $F$ over the reals and also over $\Z_q$, by the tree calculation in
Section~\ref{sec:tools}. For $D\subseteq E\setminus F$ the rank lost on deleting $D$ in the quotient is
\[
        (r(E)-r(F))-(r(E\setminus D)-r(F))=d_E(D).
\]
Thus the quotient inherits~\eqref{drop}. Solve the
quotient first. The remaining target lies in the modular image of $F$. We solve on $F$ directly below. The additional cycle hypotheses
will be checked separately for the restriction and the quotient.

For $s=1$, each of the at least $q-1$ columns is, up to sign, a unit multiple $1$ or $2$ of
the same primitive column. Adding a binary choice of a unit increases a nonempty proper sumset
in $\Z_q$ by at least one, since translation by the unit generates the group. This solves rank
one.

\sub{Applying the two ranks on a flat}
Henceforth $s\ge2$. In our applications $f(s)\ge qs$. Retain any $m=\lceil f(s)\rceil$ columns $D$ of
$F$. They span $F$ by minimality. They have its modular image by the rank description in
Section~\ref{sec:tools}. The retained graph on $U$ is connected. Indeed two or more components
with edges contradict the same sum of strict bounds as for $F$. An isolated vertex would lower
the rank in the full-rank case and also in the balanced site-free case.

If $F$ is balanced without sites, take $\tau=m/s-q$. Since $g=r$ on $F$, the smaller-rank
bounds and monotonicity give the strict hypothesis of Lemma~\ref{metric}. The resulting $X$ is
in the box, and Lemma~\ref{round} cannot give an unbalanced zero component. This solves $F$.
In the full-rank case $|U|=s$, $g(D)=s-1$ and we take
\begin{equation}\label{taudef}
                       \tau=\frac{m-qs}{s-1}.
\end{equation}
Provided $f(i)\le qi+\tau(i-1)$ for $1\le i<s$, Lemma~\ref{metric} again applies. In fact a
connected component of rank $i<s$ in a proper sublist has fewer than $f(i)$ columns and
graphic rank at least $i-1$. A connected component of rank $s$ spans all vertices, has graphic
rank $s-1$ and has fewer than $m$ columns. Sum these bounds over components with edges.

Choose $w$ as in Lemma~\ref{tie} on the entire flat, using the rule following~\eqref{pay} for
extra columns. In a rounding obstruction $\eta$ has nonempty support. Otherwise the sole zero
component would give $\ell\le1$ without sites and $\ell=0$ with sites. Every graphic basis of
$D$ is a spanning tree on $U$ and crosses each of the $\ell$ disjoint cuts of the odd zero
components of $F$. Therefore
\begin{equation}\label{strictpay}
                              D_h(\eta)>\tau\ell/2 .
\end{equation}
Indeed a weak inequality follows from~\eqref{pay}. Equality would force the sign rule. Without
sites at least two odd zero components are necessary, contrary to Lemma~\ref{tie}(ii). With
sites at least one is necessary, contrary to Lemma~\ref{tie}(i).

\sub{A bound depending on the number of separated cycles}
Let $b\ge2$ be an integer. In every component without sites assume that there are at most $b$
pairwise anticomplete negative cycles. In a component with sites assume at most $b-1$ such
cycles avoiding all sites. Put
\[
 a(j)=2-\frac{2}{\min(j,b-1)}\quad(j\ge1),\qquad
 f(1)=q-1,\qquad f(k)=qk+(k-1)a(k-1)\quad(k\ge2).
\]

\begin{prop}\label{interpolate}
Under these cycle bounds, \eqref{drop} with the displayed $f$ implies strong $\Z_q$-connectivity.
\end{prop}
\begin{proof}
The restriction to a full-rank flat keeps all internal adjacencies and sites. If that
restriction has no sites in a parent with sites, its cycles avoid all parent sites. A balanced
site-free restriction contains no negative cycle. Upon contracting such a restriction, at most
one cycle of an anticomplete family uses the identified vertex. If a cycle does so, lift it along the switched positive tree
between its two attachments. The other cycles in that family avoid the contracted
set and have no link to it. Avoidance of sites is preserved.

After a full-rank contraction each remaining component contains a site by connectedness.
Cycles avoiding the new sites have no link to the deleted vertices. If the parent had no
sites, a negative cycle in $F$ can be added to any such family. If the parent had sites, the
family already avoids them. This proves inheritance in every case.

For $k\ge2$ the ratio $f(k)/k=q+(1-1/k)a(k-1)$ is nondecreasing
and exceeds $f(1)$. In~\eqref{taudef} we have $\tau\ge a(s-1)$, so the
required bounds for $i<s$ follow from monotonicity of $a$. Put $u=\min(s-1,b-1)$. The support
is nonempty, hence $\ell\le s-1$. The negative cycles in the odd zero components are pairwise
anticomplete and avoid sites. Thus with sites $\ell\le\min(s-1,b-1)=u$, and without sites
$\ell\le\min(s-1,b)\le2u$.
Now~\eqref{strictpay} gives
\[
                         D_h(\eta)>\ell-\ell/u,
\]
contradicting Lemma~\ref{round} in either case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pack}]
For $b$ larger than the number of vertices, $f(k)=(q+2)k-4$ for $2\le k\le r$. For $b=3$ we
have $f(k)\le(q+1)k$. Apply Proposition~\ref{interpolate}.
\end{proof}

\sub{The obstruction at the conjectured packing}
At $\tau=0$, the strict inequality~\eqref{strictpay} only guarantees that the slack is
positive. We now use integrality separately on the connected components of the support.

\begin{proof}[Proof of Theorem~\ref{hub}]
Take $f(1)=q-1$ and $f(k)=qk$ for $k\ge2$. Exclude the configuration in Theorem~\ref{hub}. In
a component with sites also exclude two anticomplete negative cycles avoiding all sites
together with a connected set containing a site, disjoint from both cycles and adjacent to
both.

We check the induction. Restrictions inherit the exclusions as in
Proposition~\ref{interpolate}. In a balanced site-free contraction, a connecting set using the
identified vertex expands to include the whole contracted part. If a cycle uses that vertex
instead, lift the cycle on the positive tree. When the connecting set reaches the cycle
through an attachment elsewhere in the part, extend the set from the attachment along the tree
until just before it first meets the lifted cycle. The other cycles have no link to the part.
These operations also preserve the site condition. After full-rank contraction a forbidden
triple lifts unchanged. For a forbidden pair, an old site in the connecting set suffices.
Otherwise a new site gives a link from that set to $U$, and neither cycle is adjacent to $U$.
Extend the connecting set within $U$ to a site there, if one exists. If there is none, extend
it up to but excluding a negative cycle of $F$. This gives a forbidden triple.

On the full-rank flat, suppose rounding fails. Split the support of $\eta$ into connected
components $A$ and put $\eta_A=\eta\one_A$ coordinatewise. Their slacks are nonnegative
integers summing to $D_h(\eta)$, since no link joins different components of the support. Set
$\eta$ to zero on the $j$ components having positive slack. The new potential has slack zero
and therefore satisfies the sign rule. By Lemma~\ref{tie} its zero vertices induce a connected
graph $K$ containing all $\ell$ original odd zero components and also the root if there are
sites.

\smallskip\noindent\emph{Counting the connections.}
Mark the $\ell$ original odd zero components. With sites, also mark the original zero
component of the root if the root was zero. Otherwise attach a new pendant vertex to the root
in $K$ and mark that vertex. The marked sets are pairwise anticomplete. If there are $k$
marks, Lemma~\ref{round} gives
\[
                       j\le D_h(\eta)\le k-2 .
\]
Delete the marks from $K$. Any remaining component touching at least two marks contains one of
the $j$ components just set to zero. Otherwise it consists of original zeros and cannot
connect distinct marks. Thus at most $j$ remaining components touch two or more marks. If each
touched at most two, replacing each such component by a single link between the marks it
touches would give a connected graph on $k$ vertices with at most $k-2$ links.

Some component therefore touches at least three marks. Choose three of them. In each chosen
odd component take a negative cycle and extend the connecting component along a path up to but
excluding that cycle. If the root mark was chosen, include it in the connecting set, or
discard the dummy pendant vertex if used. In that case the connecting set contains a site and
the other two cycles avoid sites. In either case we obtain a forbidden configuration.
\end{proof}

\sub{Why counting all unbalanced components loses information}
Let $q\ge5$ be odd. Join a centre by three positive links to each of $q$ leaves,
and add $q-2$ negative loops at
each leaf. Index leaves and bases cyclically. In basis $i$ take a link and a loop at $i$, a
link at each of $i+1,i+2$, and a loop at every other leaf. Each set spans all vertex
coordinates, and the copies can be assigned disjointly. Thus there are $q$ bases using every
edge.

For arbitrary real numbers $\alpha_e$ of total zero, take $\eta=1$ at the centre and,
independently at each leaf, take zero with probability $2/3$ and one otherwise. Then $\mathbb
E|d_e|=2/3$ on every edge. If $L$ counts unbalanced zero components, then
$\mathbb E L=2q/3$. Taking expectations shows that no such weights can give $\sum_e\alpha_e|d_e|\ge L-2$ for every potential.
Yet the graph is strongly $\Z_q$-connected. Direct the links away from the
centre and take loop columns $+2e_v$. In binary coordinates, the loops at each leaf
allow $q-1$ of the $q$ possible residues, excluding at most one of the four link counts
$0,1,2,3$. A consecutive pair remains at each leaf, and their sums cover $\Z_q$ at the centre.
The parity test in~\eqref{odd} distinguishes the components that actually constrain rounding.

\clearpage
\section{Prescribing values in integer flows}\label{sec:pin}

Throughout this section $q=2p+1\ge5$ and $G$ has $q+2$ disjoint frame bases. On a
bridgeless graph Theorem~\ref{pack} and~\cite[Theorem~A]{H} give an integer flow with
magnitudes in $\{p,p+1\}$. We ask how much of this flow can be prescribed. All signed
values refer to the fixed reference bidirection.

\begin{thm}\label{pin}
Suppose $\la\ge3$. On three distinct edges prescribe arbitrary residues from $\{p,-p\}$
modulo $q$. On any two of them choose exact representatives in $\{\pm p,\pm(p+1)\}$.
There is an integer flow with magnitudes in $\{p,p+1\}$ meeting these requirements.
All three representatives can be prescribed exactly if
\[
       \la\ge6\ \text{for }q=5,\qquad
       \la\ge4\ \text{for }q\ge7.
\]
For $q\ge11$ and $\la=3$, all three values may still be prescribed exactly if deleting
the three edges leaves a connected graph.

In each assertion one may also prescribe the residues on \emph{all} remaining edges,
provided they give a modular flow with values in $\{p,-p\}$ and agree with the given
residues. The sole exception to this additional conclusion is the case of three exact
values at $q=5$ and $\la=6$.
\end{thm}

The two tasks are to extend three residues to a modular flow and to lift such a flow
while keeping the exact values. At $q=5$ and connectivity six, the cuts that can
obstruct the second step form a chain of length at most three. We use this chain to make the first choice.

\sub{Extending the three residues}
Deleting the three edges leaves at least $q-1$ whole bases, so the rank and the modular
image are unchanged. Indeed, a frame basis generates the image over every odd
modulus by the tree calculation in Section~\ref{sec:tools}. A further deletion of rank
drop $d>0$ has size at least $(q+2)d-3$, since deleting all these edges from $G$ has
the same rank drop. This is at least $q-1$ for $d=1$ and at least $(q+2)d-4$ for
$d\ge2$. Thus Theorem~\ref{pack} applies. Choose signs on the
three edges so that $ps_e$ gives the required residues and cancel their boundary on the
remaining graph. This gives $s\in\{\pm1\}^E$ with $Bs=0$ modulo $q$.

\sub{Two inequalities for a failed lift}
Fix any such $s$. Let $D$ be the set of $k$ edges with exact values $a_e$ and write
$H=G-D$, identifying a subgraph with its edge set in matrix subscripts and sums. For
$e\in H$ let $\varphi_e\in\{p,p+1\}$ represent $ps_e$ and put
\[
                    h=(B_H\varphi+B_Da)/q.
\]
This vector is integral. The graph $H$ is connected under the hypotheses of
Theorem~\ref{pin} and has the original rank. In the balanced case $h$ has switched
total zero. Otherwise its total is even since $q$ is odd. Thus $h\in B_H\Z^H$. A binary
solution of $B_H y=h$ gives the required lift $\varphi-qy$ on $H$.

Suppose no such solution exists. Take the potential $\eta$ from Lemma~\ref{round} on $H$,
with slack $\Sigma$ and odd zero components $R_1,\ldots,R_\ell$. Put $d_e=b_e^\tr\eta$
on all edges. The cost $C_e=q(d_e)_+-d_e\varphi_e$ on $H$ is at least $p|d_e|$, and
\begin{equation}\label{pinbasic}
 q(\ell-2)\ge q\Sigma=\sum_{e\in H}C_e-\sum_{e\in D}d_e a_e .
\end{equation}
The zero potential is impossible since it gives $\Sigma=0$ and $\ell\le1$.
Also $B^\tr\eta\ne0$, since otherwise $\Sigma=0$ and connectivity forces $\eta$ to
be nonzero at every vertex, giving $\ell=0$. Thus the support of $B^\tr\eta$ meets every frame basis, giving
\begin{equation}\label{pinsupport}
                    q\Sigma\ge p(q+2-k)-2k(p+1).
\end{equation}

For each $R_i$ define the cut weight
\[
 W_i=\sum_{e\in\delta_H(R_i)} C_e+
                  \sum_{e\in D\cap\delta_G(R_i)}|a_e|.
\]
Each term is at least $p$. Moreover, \emph{$W_i$ is odd}. Indeed, sum the equation
for $qh$ on $R_i$ modulo two. Internal edges have even column sum, and on
$\delta_H(R_i)$ we have $|d_e|=1$. Hence
\[
 W_i\equiv h(R_i)-\sum_{e\in\delta_H(R_i),\,d_e>0}
                         \one_{R_i}^\tr b_e\equiv1\pmod2
\]
by~\eqref{odd}. Let $A$ be the least odd integer at least $p\la$. The cuts in $H$ are
disjoint. For $e\in D$, the quantity $2|a_e|-d_e a_e$ is at least $|a_e|$ times the
number of zero ends of $e$, so it covers every contribution of $e$ to the $W_i$.
Consequently
\begin{equation}\label{pincut}
 A\ell\le\sum_i W_i\le q\Sigma+2\sum_{e\in D}|a_e|,
 \qquad (A-q)\ell\le 2k(p+1)-2q.
\end{equation}

\sub{When every extension lifts}
For $k=2$, \eqref{pinsupport} gives $q\Sigma\ge pq-4(p+1)>-q$, so $\ell\ge2$.
But $A-q\ge2$ and~\eqref{pincut} gives $(A-q)\ell\le2$.

For $k=3$ the two bounds give
\[
             q\Sigma\ge 2p^2-6p-6,\qquad (A-q)\ell\le2p+4 .
\]
If $p\ge3$ the first bound exceeds $-q$, so $\ell\ge2$. At $\la\ge4$ this contradicts
$A-q\ge2p$. At $\la=3$ with $p\ge5$, the first bound exceeds $q$, giving $\ell\ge4$,
whereas $(p-1)\ell\le2p+4$ gives $\ell<4$.

Now take $p=2$ and $\la\ge6$. Then $A-q\ge8$, so $\ell\le1$. If $\ell=0$, then
$-10\ge q\Sigma\ge-10$. Equality in~\eqref{pinsupport} requires all three prescribed
edges to have $|d_e|=2$ and exactly four edges of $H$ to have $|d_e|=1$, with all other
$d_e$ zero. These four links form the cut of the support of $\eta$, a contradiction.
Thus $\ell=1$ and $A=13$, which forces $\la=6$.

\sub{The possible obstructions at six}
Write $R=R_1$ and $S=V\setminus R$. We have equality throughout
\[
                    13\le W_1\le5\Sigma+2\sum_{e\in D}|a_e|\le-5+18=13 .
\]
Thus all prescribed magnitudes are three, $|\delta_G(S)|=6$ and at most one prescribed
edge crosses this cut. Indeed, each edge costs at least two and each prescribed edge
costs three. Every edge of $H$ outside the cut has $d_e=0$. Any further zero
component would therefore have no edge to the support of $\eta$ in $H$, contradicting
connectivity. Thus $\eta$ is nonzero everywhere on $S$. No prescribed edge lies inside
$R$, since it would contribute six to the middle bound and nothing to $W_1$.
For each prescribed edge $e$, equality requires $d_e a_e$ to be three times the number
of its ends in $S$. Thus multiplying the rows in $S$ by their respective $\eta_v$
makes $H[S]$ positive and makes each prescribed incidence in $S$ contribute $+3$.
The graph $H[S]$ is connected. Otherwise deleting $D\cup\delta_G(S)$ leaves at least
two balanced components, a rank drop of at least two since $H[R]$ is unbalanced.
This would require at least fourteen deletions, but there are at most nine.

Call a nonempty proper set $S$ \emph{critical} if it has the following properties,
which depend only on $G$ and the prescriptions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H[S]$ is connected and balanced, and $H[V\setminus S]$ is connected and unbalanced.
\item $|\delta_G(S)|=6$, every prescribed edge has an end in $S$, and
at most one prescribed edge crosses the cut.
\item One can switch $H[S]$ positive so that every prescribed incidence in $S$ contributes
$+3$.
\end{enumerate}
Every failure just considered gives a critical set.

\sub{The critical sets form a chain}
Two critical sets $S,T$ meet since each
contains at least five of the six prescribed ends. If they were incomparable, deleting
$D\cup\delta_G(S)\cup\delta_G(T)$ would leave at least three balanced components, one
or more in each of $S\cap T$, $S\setminus T$ and $T\setminus S$. This costs at most
fifteen edges, whereas seven bases require at least twenty-one. Moreover, the switchings
on nested sets agree. On the smaller connected set they can differ only by a simultaneous
reversal, which the prescribed incidences exclude.

There are at most three critical sets. Indeed, if there are $m$ of them, deleting
their cuts and $D$ separates off at least $m$ nonempty balanced pieces, one for
each successive difference in the chain, starting with the smallest set itself.
Hence $7m\le6m+3$ by~\eqref{base}.

\begin{proof}[Completion of the proof of Theorem~\ref{pin}]
Only $q=5$, $\la=6$ and three exact values remain. If there is no critical set,
every extension lifts. Otherwise list all critical sets in increasing order
$S_1\subsetneq\cdots\subsetneq S_m$ and put $S_0=\varnothing$. Perform the switching on $S_m$. On each edge of $\delta_H(S_i)$
prescribe the residue giving contribution $-3$ modulo five at its end in $S_i$.
These choices agree whenever a link crosses several cuts, because its inside end is the
same. They exclude every obstruction. Indeed, for the critical set of an obstruction,
the potential after switching is one inside and zero outside. On every crossing edge
of $H$, $d_e\varphi_e\equiv-3\pmod5$, so $C_e=3$. Every crossing edge of $D$ also
contributes three. This gives $W_1=18$, contradicting $W_1=13$.

We now extend these choices, first on the layers and then on the complement of
the largest set. If $c_i$ prescribed edges cross the cut of
$S_i$, there are $6-c_i$ prescribed ends in $S_i$ and $6-c_i$ crossing links of $H$.
Their contributions cancel in total. All internal edges of $H[S_i]$ are positive.
Subtracting consecutive totals shows that the residual boundary on each layer
$L_i=S_i\setminus S_{i-1}$ has total zero modulo five.

For a partition of $L_i$ into $j\ge2$ parts, let $P$ be the crossing links within
$H[L_i]$. Delete $P$, $D$ and the cuts of $S_i$ and $S_{i-1}$. The $j$ parts are
balanced, as is $S_{i-1}$ if nonempty. Since $G$ is unbalanced, the seven bases give
\[
        |P|\ge
        \begin{cases}
           7j-9 & i=1,\\
           7(j+1)-15 & i>1
        \end{cases}
        \quad\ge 5(j-1).
\]
Thus each nonsingleton layer has five disjoint spanning trees~\cite{NW,T}. The ordinary
orientation theorem~\cite[Theorem~8]{M} supplies the required residues there, by
dividing the target by two and multiplying the resulting signs by two. On a singleton
the total condition suffices. Positive loops are free.

Finally put $K=H[V\setminus S_m]$. For $F\subseteq E(K)$ write $d=d_{E(K)}(F)$.
Deleting $F\cup D\cup\delta_G(S_m)$ causes a rank drop of $1+d$, since $H[S_m]$ is
connected and balanced while $K$ is connected and unbalanced. Thus $|F|\ge7(1+d)-9
=7d-2$. Theorem~\ref{pack} applies to $K$, whose modular image is the entire module.
Multiplying the resulting signs by two, as on the layers, completes the modular flow.
The preceding argument guarantees a lift.
\end{proof}

\Needspace{17\baselineskip}
\sub{A chain of length three}
Take a path $v_0v_1v_2v_3$ with six positive copies of each link. Put three
negative loops at $v_0$ and seven at $v_3$. Prescribe $+3$ on each loop at $v_0$,
taking each column to be $2e_{v_0}$. The three proper initial segments are
critical. The numbers on the links and loops indicate multiplicities.

\begin{center}
\begin{tikzpicture}[x=2.3cm,y=1cm,thick]
\foreach \i in {0,1,2} {
  \draw[double,double distance=2.8pt] (\i,0)--(\i+1,0);
  \node[above,font=\small] at (\i+.5,.1) {$6$};
}
\draw (0,0) .. controls (-.55,.7) and (-.55,-.7) .. (0,0);
\draw (3,0) .. controls (3.55,.7) and (3.55,-.7) .. (3,0);
\node[left,font=\small] at (-.68,0) {$3\,(-)$};
\node[right,font=\small] at (3.44,0) {$7\,(-)$};
\foreach \i in {0,1,2,3} {
  \fill (\i,0) circle (1.9pt);
  \node[below] at (\i,-.03) {$v_{\i}$};
}
\foreach \i in {1,2,3} {
  \draw[thin,dashed] (-.43-.06*\i,-.48-.21*\i) rectangle (\i-.63,.47+.16*\i);
  \node[fill=white,inner sep=1pt,font=\small] at (\i-.79,-.48-.21*\i) {$S_{\i}$};
}
\end{tikzpicture}
\end{center}
Each basis uses one loop at $v_3$ and three of the four other column types.
Any three work, since the four types form a circuit modulo $e_{v_3}$. Omit the loop
type at $v_0$ in four bases and each link type in one. This uses exactly the
available copies. The prescription in the proof gives a contribution of $-3$
modulo five at the left end of every link.

\sub{Sharpness}
For $k=2,3$ join two vertices by $k$ positive links and put $q+2$ negative loops at each
vertex. The loops alone give $q+2$ disjoint frame bases. Every integer flow has even
total on the links. Prescribing one odd magnitude and $k-1$ even magnitudes there is
impossible. This proves sharpness of connectivity three for two exact values and, for
$q\ge7$, connectivity four for three exact values. It also explains the connectedness
proviso at connectivity three.

For $q=5$, join two vertices by five positive links and put three negative loops at one
vertex and seven at the other. Pair each of the latter seven loops with a distinct
link or a loop at the first vertex to get seven bases. Prescribing $+3$ on all three
loops at the first vertex, with positive loop columns, requires the five links to
cancel eighteen units. They can cancel at most fifteen. Thus six is best possible.

\begin{example}[Why the choice of residues matters]
Take a star with $n$ leaves and replace each spoke by $m$ positive links directed from
leaf to centre. Put $q+2$ negative loops at each leaf and three at the centre, with
positive loop columns. Prescribe $+(p+1)$ on each central loop. Basis $i$ uses the
$i$th loop at every leaf and one further edge incident with the centre, distinct for
each basis. This is possible in each row of the table since $nm+3\ge q+2$. The
edge-connectivity is $m$, and deleting the three central loops leaves a connected graph.
\[
\begin{array}{ccccc}
q&n&m&\text{residues on each bundle}&\text{sum }L\\ \midrule
5&1&6&(2,2,2,2,2,3)&13\\
7&5&3&(3,3,3)&9\\
9&3&3&(4,4,5)&13
\end{array}
\]
In each row $nL\equiv6(p+1)\pmod q$, so the centre is balanced modulo $q$. At each leaf
choose loop residues in $\{p,p+1\}$ to cancel $L$. Changing a loop from $p$ to $p+1$
adds two, a unit modulo $q$, and there are at least $q-1$ loops.

In a congruent integer lift each bundle has even sum by its leaf equation. This sum is
at most $L$ and congruent to $L$ modulo $q$. Since $L$ is odd, it is at most $L-q$.
But $n(L-q)<6(p+1)$ in each row, contradicting the centre equation. In the first row Theorem~\ref{pin} gives an integer flow with the prescribed central values,
so one must change some of the other residues. The last two rows show why the assertion about \emph{every} extension
at connectivity three requires the restriction $q\ge11$ among odd $q\ge7$.
They do not rule out choosing a different extension.
\end{example}

\Needspace{9\baselineskip}
\begin{example}[Bridges]
A positive star with seven leaves and seven negative loops at each leaf has seven disjoint
frame bases. Take the $i$th spoke and the $i$th loop at every leaf in basis $i$. As
in~\cite[Remark~1]{H} and~\cite[Example~4.5]{J}, all spokes have even value in an integer
flow. Seven magnitudes two cannot balance at the centre. Yet there is a real $5/2$-flow.
Balance four unit spokes against three of magnitude $4/3$. At a leaf with spoke magnitude $b$
use four loop values $1$ and three values $-(4-b/2)/3$, reversing all seven as needed. Their
total contribution has magnitude $b$ and all magnitudes lie in $[1,3/2]$.
\end{example}

\Needspace{14\baselineskip}
\section{Two-element lists on forests of parallel links}\label{sec:forest}

In this section $p$ denotes an odd prime. Liu, Han and Lai~\cite{LHL} studied weighted modulo
orientations. Over $\F_p$ an arbitrary two-element list is a translate of $\{-a,a\}$ for some
nonzero $a$, so list completion includes this weighted problem. For general vector
configurations, Keevash~\cite{K} and Zhou~\cite{Z} obtain an additive basis of size $(p-1)r$
from $2(p-1)$ bases. Zhou's choice also works under independent nonzero rescalings. For the signed graphs below we can work with $p$ bases even with one edge
missing. The proof omits one edge in each bundle of a tree. Once we root the tree,
the sizes of the descendant subtrees determine which coefficient each bundle must supply. At $p=3$ the result
for all signed graphs is~\cite[Theorem~1.2]{J}.

\begin{thm}\label{forest}
Suppose deleting the loops and replacing all links on each vertex pair by a single edge gives
a forest. Both signs of link may occur in a bundle. Assume
\begin{equation}\label{short}
                    |F|\ge p\,d_E(F)-1\qquad(F\subseteq E).
\end{equation}
There is a fixed union $J$ of $p-1$ disjoint frame bases with the following property. Given
any compatible $\beta$ over $\F_p$, any values on $E\setminus J$ and any two-element lists on
$J$, one can choose a value on each edge of $J$ from its list so that $Bx=\beta$.
\end{thm}

\sub{The coefficient}
In independent row coordinates identify each column $b$ with the linear form $b^\tr x$. Write
$P_A$ for the product of a labelled list $A$ of forms. In the truncated ring
\[
             \F_p[x_1,\ldots,x_r]/(x_1^p,\ldots,x_r^p)
\]
the degree $r(p-1)$ part is spanned by $\prod_i x_i^{p-1}$. Denote extraction of its
coefficient by $\Top_r$. Nonvanishing in this degree is invariant under invertible linear
changes of variables, which preserve the ideal by the Frobenius identity.

If $|J|=(p-1)r$ and $\Top_r P_J\ne0$, then every rank-$i$ sublist of $J$ has size at most
$(p-1)i$, by taking its span into the first $i$ coordinates. Matroid partition~\cite{E} gives
the asserted decomposition into bases. For the list assertion subtract the prescribed
contribution from the target to get $\gamma$ in independent rows. On edge variables $y_e$,
$e\in J$, the indicator of $B_J y=\gamma$ is
\[
               \prod_{i=1}^r\big(1-((B_Jy)_i-\gamma_i)^{p-1}\big).
\]
The coefficient of $\prod_{e\in J}y_e$ is $(-1)^r((p-1)!)^r\Top_r P_J$ by multinomial
expansion. This is nonzero, so the Combinatorial Nullstellensatz~\cite{A} gives a solution on
the grid of lists. Compatibility restores the dependent rows.

\begin{lem}\label{coeff}
Let $0\le a,b\le p-1$, $a+b>0$, and let $0\le j,k<p$ satisfy $j+k=a+b-1$. One can omit one
factor of $(x+y)^a(x-y)^b$ so that the coefficient of $x^jy^k$ in the remaining product is
nonzero in $\F_p$.
\end{lem}
\begin{proof}
If an exponent vanishes, use the binomial theorem. Otherwise set $N=a+b-2$ and let
$C_i=[x^i](x+1)^{a-1}(x-1)^{b-1}$, with $C_i=0$ outside $[0,N]$. Failure gives $C_{j-1}\pm
C_j=0$ for both signs, so both entries vanish. The end coefficients are nonzero, hence $1\le
j\le N$. Differentiation after multiplication of the logarithmic derivative by $x^2-1$ gives
\[
                  (i+1) C_{i+1}=(a-b)C_i+(i-1-N) C_{i-1}.
\]
Since $j+k=N+1$ with $j,k<p$, both $j-1$ and $j$ belong to the interval below.
The two zeros propagate throughout $\max(0,N-p+1)\le i\le\min(N,p-1)$. Indeed the divisors
$i+1$ upwards and $N-i+1$ downwards are between one and $p-1$ whenever the next index is in
range. This kills the homogeneous product $(x+y)^{a-1}(x-y)^{b-1}$ modulo $(x^p,y^p)$,
contradicting the invertible change to $x+y,x-y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{forest}]
Allow half-edges for induction and discard zero columns. In positive rank choose an
inclusion-minimal nonempty sublist $D$ with $|D|\ge p r(D)-1$, possible by~\eqref{short}.
Since $|D|>r(D)$, deleting a redundant column shows that equality holds. Every proper nonempty
sublist $A$ has $|A|<p r(A)-1$. Thus $D$ is connected on its incident vertices by adding over
components.

Contract its closure as in Section~\ref{sec:pack}. The quotient inherits~\eqref{short}.
Contracting a connected subtree or deleting vertices preserves the forest hypothesis. Extra
columns in the closure can be left unselected. A nonzero top product on $D$ combines with one
on the quotient. In coordinates adapted to the span of $D$, the first product uses full degree
there, so each selected quotient factor contributes only its projection. It remains to
construct the selection on $D$.

In rank one take all $p-1$ columns. In higher rank $D$ cannot be balanced without sites.
Otherwise switching would give a tree with one direction per bundle, each of multiplicity at
most $p-1$, too few for $p r(D)-1$. Its rank is therefore the number $n$ of its incident
vertices.

Root the underlying tree. For a nonroot vertex $v$ let $S_v$ be its descendant subtree
including $v$, $m_v$ the number of columns internal to $S_v$ including loops and half-edges,
and $k_v$ the size of its bundle to its parent. Put $t_v=m_v+k_v-p|S_v|$. Then $0\le t_v\le
p-1$. For the lower bound, the remainder outside $S_v$ has at most $p(n-|S_v|)-1$ columns. For
the upper bound count on $S_v$ together with its parent. Also $t_v\le k_v-1$ by $m_v\le
p|S_v|-1$.

Process the vertices upwards, omitting one factor from each parent bundle. After extraction of
exponent $p-1$ throughout each child subtree $S_u$, it leaves a nonzero scalar times
$x_v^{t_u}$. Thus, if $h_v$ counts the one-vertex columns at $v$, the exponent already present
at $v$ is
\[
              c_v=h_v+\sum_{u\text{ child of }v}t_u=m_v-p(|S_v|-1).
\]
For $v$ other than the root, $0\le c_v\le p-1$ and $(p-1-c_v)+t_v=k_v-1$. The bundle to the
parent $w$ consists, up to rescaling, of $x_v\pm x_w$, with each multiplicity at most $p-1$.
Lemma~\ref{coeff} permits the omission of one factor and extraction of $x_v^{p-1}$, leaving
the required nonzero multiple of $x_w^{t_v}$. At the root the final exponent is $p-1$ by
$|D|=pn-1$. Within this minimal list, the omissions form a spanning tree.
This gives a nonzero top coefficient on $D$ and finishes the induction.
\end{proof}

\sub{Open problem}
Let $p\ge5$ be prime and let $G$ be any signed graph satisfying~\eqref{short}.
Must $G$ have $p-1$ disjoint frame bases whose union $J$ has the completion property of
Theorem~\ref{forest}? The same $J$ must work for every compatible boundary, every
assignment on $E\setminus J$ and every choice of two-element lists on $J$.

An affirmative answer would prove the signed modular Nash--Williams conjecture for
prime moduli. Take the list $\{-1,1\}$ on each edge of $J$ and fix arbitrary signs
on the remaining edges.

\clearpage
\pdfbookmark[1]{AI disclosure}{disclosure}
\section*{AI disclosure}
The author used Astra 6.3 to assist in preparing the manuscript. The author has verified all results, proofs and references and takes full responsibility for the content of the paper.

\phantomsection

\end{document}